\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}

\definecolor{nav}{RGB}{19,75,91}
\hypersetup{colorlinks=true,urlcolor=nav,linkcolor=black,citecolor=nav,pdfauthor={Jiarui Zhang},pdftitle={Integral transfers from closed manifolds to two- and three-complexes}}
\begin{document}
\begin{center}
{\small\sffamily\color{nav} PREPRINT\qquad JANUARY 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{nav} Integral transfers from closed manifolds\\[3pt]to two- and three-complexes\par}
\vspace{8pt}
{\large \href{https://orcid.org/0009-0007-3220-6520}{Jiarui Zhang}\par}
\end{center}
\begin{abstract}
Let $Y$ be a connected finite CW complex of dimension two or three. We construct a map from a connected closed oriented smooth manifold of dimension one higher that is surjective on fundamental groups. Over the integral group ring of the target, the induced chain map admits a transfer whose composite is homotopic to multiplication by 2 in dimension two and by 12 in dimension three. The same map works for every pulled-back coefficient system. In dimension three the multiplier factors into a doubling of the attaching classes and a weighted bordism construction.
\end{abstract}
\section*{1.\enspace Statement}\label{I-statement}

Let \(Y\) be a connected finite CW complex, with \(\pi=\pi_1Y\). For a map \(f:X\to Y\), write \(C_Y(X)\) for cellular chains with integral group-ring coefficients pulled back from \(Y\). Equivalently, take the pullback of the universal cover of \(Y\) to \(X\) and use right deck actions. All assertions involving cellular chains are up to passage to cellular models. A transfer of multiplier \(a\) means a right \(\mathbb{Z}\pi\)-linear chain map \(s\) such that

\[
C_Y(Y)\xrightarrow{s} C_Y(X)\xrightarrow{f_*} C_Y(Y),
                   \qquad f_*s\simeq a\,1 .                        \tag{1}
\]

This gives natural maps on homology for every left module, with the same composite. The homotopy in (1) is taken \textbf{before} tensoring. In particular no flatness condition or finite generation of the local coefficients is needed. There is also the dual assertion for cohomology. It is the same map \(f\) for every coefficient ring.

\par\medskip\noindent\textbf{Theorem 1.} Suppose \(d=\dim Y\) is two or three. There is a connected closed oriented smooth \((d+1)\)-manifold \(M\) and a map \(f:M\to Y\) surjective on fundamental groups, admitting a transfer as follows.

\[
(d,\dim M,a)=(2,3,2)\quad\text{or}\quad (3,4,12).                                                       \tag{2}
\]

The construction gives homological splittings after inverting
the multiplier, for one fixed map and all pulled-back coefficient
systems. The target need not admit a manifold thickening of codimension one. In particular our source is not required to retract onto the target. We do not obtain a section on fundamental groups. Covers pulled back by this procedure all contain the kernel of the epimorphism.

\section*{2.\enspace Closing a boundary with weights}\label{I-closing-a-boundary-with-weights}

Let \(C\) be a compact connected oriented \(n\)-manifold with nonempty boundary. Give each boundary component \(B\) its boundary orientation. Write \(Z\) for \(C\) with each \(B\) separately collapsed to a point. Use also \(Z_c\), formed by attaching a cone to each \(B\). Collapsing those cones gives a homotopy equivalence \(q:Z_c\to Z\), since they are disjoint contractible subcomplexes. We use \(d<n\).

Take copies of \(C\) with signs \(\epsilon_i=\pm1\) on their orientations and integer weights \(\lambda_i\), and set \(a=\sum_i\lambda_i\). For each \(B\) let \(W_B\) be a connected oriented manifold with boundary identified with the disjoint union of the copies of \(B\) with signs \(-\epsilon_i\). Gluing produces a closed oriented manifold \(M\). Write \(j_i:B\to W_B\) for the parametrizations from the original \(B\). Folding the copies of \(C\) and collapsing each \(W_B\) gives \(g:M\to Z\). This map is onto on fundamental groups because \(C\to Z\) is, by van Kampen.

\par\medskip\noindent\textbf{Lemma 2.} Suppose \(H_j(B;\mathbb{Z})\) is free abelian for \(j<d\) and

\[
\sum_i\lambda_i(j_i)_*=0
       \quad\text{on } H_j(B;\mathbb{Z}),\qquad 0<j<d,              \tag{3}
\]

for each \(B\). On chains through degree \(d\) there is a lift of \(a\,q_*\) to \(M\), with equality after projection by \(g\). This works over the group ring of any space under \(Z\), with coefficients pulled back along the displayed maps. When only selected boundary components are coned, the same construction applies on those components, provided the weighted map on the remainder has already been specified.

\par\smallskip\noindent\textit{Proof.} Choose compatible CW models or triangulations. Over a boundary and its cone, and over the associated \(W_B\), the local system is canonically constant with the fiber at the collapsed point. On each cell of \(C\) use the weighted sum of its copies, with the original cell orientations regardless of the signs on the manifolds. For \(B\) use the cellular chain map \(\mu=\sum_i\lambda_i(j_i)_\#\) to \(W_B\). It is chain homotopic through degree \(d-1\) to the augmentation followed by \(a\) times one chosen vertex of \(W_B\). Indeed the difference induces zero on homology in degrees zero through \(d-1\). Split each chain group into cycles and a lift of the previous boundaries, then split the cycles into boundaries and representatives of free homology. On a boundary take as homotopy the image under the difference map of its chosen lift, on a representative take a filling of its image, and on the chosen lifts take zero. The same prescription in degree \(d-1\) uses lifts in degree \(d\) of \(B\) and fillings in degree \(d\) of \(W_B\).

Use this homotopy for the coned cells, with convention \(\partial(\mathrm{cone}\,x)=x-\mathrm{cone}(\partial x)\) on augmented chains. Use \(a\) times the chosen vertex at the cone point. These prescriptions fit on each base and commute with the boundary. All positive-dimensional coned cells go to chains collapsed by \(g\), proving the lemma. The splittings used only ordinary integral chains of the boundary. They therefore work on every lifted copy by translation. \(\square\)

A map to \(Z_c\) or a chain map into \(C(Z_c)\) from a complex of dimension \(d\) uses only these degrees. The lemma does not state a transfer in the top dimension \(n\) of \(Z\).

\section*{3.\enspace Two-complexes}\label{I-two-complexes}

All coned spaces below use a separate cone point for each component. After collapsing a maximal tree we can use a bouquet of circles for the one-skeleton of \(Y\). Take an oriented three-dimensional handlebody \(H\) with this bouquet as spine. Realize the attaching maps of the two-cells by disjoint embedded circles in its interior, by approximating representatives in general position. The normal planes are oriented and trivial. This includes null attaching maps and repeated relators. Let \(C\) be the complement of the interiors of disjoint tubular neighborhoods. It is connected. Its outer boundary is \(\partial H\), and all the other boundaries are tori.

Collapse \textbf{only} the tori to separate points, to get \(Z\). Equivalently collapse the solid tubular neighborhoods in \(H\). This is homotopy equivalent to coning the embedded circles in \(H\), by the homotopy pushout property of the inclusions and the retractions of the neighborhoods onto the circles. Consequently \(Z\simeq Y\). This keeps the actual attaching maps and any redundant two-cells.

Take two copies of \(C\) with opposite orientations and weights one. On each inner boundary use \(W_B=B\times[0,1]\) with the two identifications differing by \(x\mapsto -x\) on the torus. This involution preserves orientation and negates \(H_1\). Thus (3) holds through degree one. Glue the two outer boundaries by the identity. The fold to \(Z\) agrees there. In the proof of Lemma 2 use the sum of the two inclusions on all of \(C\), including the outer boundary, and apply the coning prescription only on the tori. Nothing requires separate images for the two copies of a cell. If there are no tori simply use the ordinary double. Composing with cellular homotopy inverses between \(Y\) and the coned model gives (1) with multiplier two. This completes the three-manifold construction.

\section*{4.\enspace A four-dimensional bordism for the boundary}\label{I-a-four-dimensional-bordism-for-the-boundary}

\par\medskip\noindent\textbf{Lemma 3.} For any closed connected oriented three-manifold \(B\) with torsion-free first integral homology, (3) can be met in degrees one and two, with \(a=6\). The signs and weights are independent of \(B\).

\par\smallskip\noindent\textit{Proof.} Take eight weights equal to 1 and one equal to \(-2\). Give the last copy and two of the unit copies sign \(+1\), and the other six sign \(-1\). Thus

\[
\sum_i\lambda_i=6,\qquad
      \sum_i\epsilon_i\lambda_i^2=0,\qquad
      \sum_i\lambda_i^3=0 .                                      \tag{4}
\]

Put \(A=H_1(B;\mathbb{Z})\) and \(T=K(A,1)\), a torus. Let \(h:B\to T\) classify abelianization. Use the maps \(h_i=[\epsilon_i\lambda_i]\,h\) to the same torus, where brackets mean multiplication on the torus. On the disjoint union with signs \(-\epsilon_i\) the fundamental class maps to

\[
-\sum_i\epsilon_i(\epsilon_i\lambda_i)^3 h_*[B]=0
                                \quad\text{in }H_3(T;\mathbb{Z}).  \tag{5}
\]

Indeed \(H_3(T;\mathbb{Z})=\bigwedge^3 A\). This implies oriented null-bordism over \(T\). To recall the short computation, \(\Omega^{SO}_j(\mathrm{pt})=0\) for \(j=1,2,3\) (circles, surfaces and oriented three-manifolds bound). The oriented bordism spectral sequence in total dimension three gives an isomorphism \(\Omega^{SO}_3(T)\to H_3(T;\mathbb{Z})\) by the fundamental class. Equivalently split the suspension of a product of circles into spheres and use reduced bordism.

Join the components of a bounding manifold by interior connected sums over paths in \(T\), discarding any closed components. The map \(h_W:W\to T\) is surjective on fundamental groups by a unit copy. Its kernel is finitely normally generated since both groups are finitely presented. One way to see this is to present the target on the images of a finite generating set of the source. Represent normal generators by disjoint embedded interior circles. They have trivial oriented normal three-plane bundles. Surgery replacing \(S^1\times D^3\) by \(D^2\times S^2\) kills exactly their normal closure, since deleting the circles does not affect the fundamental group. The map extends over each surgery by a null-homotopy in \(T\) of the core loop. Thus we can assume \((h_W)_*\) on first homology is an isomorphism.

It now follows from the quadratic equality in (4) that the weighted sum in (3) kills first homology. For second homology take any \(u\in H^1(T;\mathbb{Z})\). The boundary of the relative class \(h_W^*u\cap[W,\partial W]\) shows

\[
\sum_i(-\epsilon_i)(j_i)_*\big(h_i^*u\cap[B]\big)
         =-\sum_i\lambda_i(j_i)_*\big(h^*u\cap[B]\big)=0
                                      \quad\text{in }H_2(W;\mathbb{Z}). \tag{6}
\]

A common boundary-convention sign has no effect. These classes on \(B\) cover \(H_2(B;\mathbb{Z})\) by integral duality. This argument kills the classes actually in \(W\), even if it has torsion. \(\square\)

The cubic condition is significant. In this construction the sum of the boundary fundamental classes must vanish in the torus. For \(B\) a three-torus the class before multiplication is nonzero. In fact the cubic condition alone implies
\(\sum_i\lambda_i\equiv0\pmod 6\), since \(x^3-x\) is a product
of three consecutive integers for each integer \(x\). Thus 6 is the smallest positive total weight for this particular system of conditions. This does not establish a lower bound of 12 for all transfers.

\section*{5.\enspace Representing the attaching spheres in opposite copies}\label{I-representing-the-attaching-spheres-in-opposite-copies}

Put \(A=Y^{(2)}\). Thicken \(A\) up to homotopy to a compact connected oriented smooth four-manifold \(H\) with nonempty connected boundary. Use zero- and one-handles for its graph and attach two-handles along disjoint framed circles in the boundary representing the relators. That boundary before the two-handles surjects on the fundamental group of the handlebody. Disjoint representatives exist in dimension three. Arbitrary framings suffice. The handles give the required homotopy type. Turning the handle decomposition upside down shows that \(\partial H\to H\) is surjective on fundamental groups.

Set \(D=H^+\cup_{\partial H} H^-\) with the second copy oppositely oriented. Projection by folding induces an isomorphism \(\pi_1D\to\pi_1H=\pi\) by van Kampen. Choose a common basepoint on the seam. Write \(i_\pm:A\to D\) for the two copies of a based homotopy equivalence \(A\to H\). Write \(r:D\to A\) for the fold followed by its homotopy inverse, so \(ri_\pm\) are the same map, based homotopic to the identity.

Represent each three-cell attaching class by a based \(\alpha_l:S^2\to A\), choosing paths and lifts consistently with the three-cells. One can first change the attaching maps by homotopies to send a chosen point of each sphere to the basepoint. We claim the following.

\par\medskip\noindent\textbf{Lemma 4.} There are disjoint embedded closed connected oriented surfaces \(\Sigma_l\) in \(D\) with trivial normal bundles. Their inclusions, with suitable basing paths, are homotopic to

\[
\Sigma_l\xrightarrow{\delta_l} S^2
                  \xrightarrow{i_+\alpha_l+i_-\alpha_l} D,        \tag{7}
\]

where \(\delta_l\) collapses the one-skeleton of a one-face cell decomposition, with degree one. The second map denotes addition of based homotopy classes. It is essential that the inclusions are trivial on fundamental groups and that the sum holds on the universal cover, not only in ordinary homology.

\par\smallskip\noindent\textit{Proof.} Choose self-transverse immersed oriented two-spheres representing the classes in the interior of \(H\), pairwise transverse with only ordinary double points in the whole family. This follows by smooth general position: the non-immersive one-jets have codimension three and triple points have negative expected dimension. Keep basing paths from the seam. In \(D\) join each sphere to its exact mirror by a thin oriented connected sum along the doubled basing path. The path can meet the seam near the common basepoint, with short displacements and seam paths for disjointness. Use the same small regular disk on the two copies and a neck disjoint from all other sheets and necks. The orientations on both punctured spheres are the original domain orientations. A framing of the connecting tube can be chosen to realize this oriented sum. The result is a family of immersed spheres \(F_l\) representing the indicated based sums. For each old double point there are now two double points of opposite signs, with corresponding preimages on the two sides. There are no other double points.

For each such pair call one local sheet the host and the other the sheet to be changed. Make the same choice at the mirror. At a self-intersection use the two distinct preimages. On the host sphere connect the host preimages by a simple arc avoiding all other marked preimages. On each sphere arrange all its host arcs disjointly: the marked points of different pairs are distinct and the complement of a finite collection of disjoint closed intervals in a sphere is path connected. The interiors of the images of all these arcs miss every other sheet. Their images have disjoint thin closed neighborhoods, including small disjoint neighborhoods of the intersections.

Remove the two little disks from the sheet to be changed and insert the normal circle bundle of the host over the joining arc. In product coordinates along the arc the old disks are normal disks at the endpoints. The opposite intersection signs give the two required boundary orientations. The replacement is an annulus and stays off the host. This operation adds a handle to the changed sheet. At a self-intersection the same local prescription applies since the two endpoint preimages on the host are not removed. The disjoint neighborhoods allow all operations at once. The result is an embedded oriented surface for each original immersed sphere.

We check the new loops. On any of the joined immersed spheres, a path from a chosen point on the neck to an old preimage and the path reflected to the other preimage project under the fold to homotopic paths with the same endpoints. For this statement one may take paths running along the neck and then along the same paths in the two punctured copies. Projection of the neck can be replaced by projection of its central arc for this path calculation, extending the path ends across the two little deleted disks. The arc projects to the basing path traversed out and back. Thus a path between corresponding preimages projects to a null loop. Every other path between these preimages has the same property since the pre-surgery domain sphere is simply connected.

A new generator crossing a tube projects, up to short radial paths in balls, to the host arc followed by a return on the changed sphere between the corresponding preimages. Each of these projects to a null loop by the preceding observation, and their endpoints project to the same old double point. A circle around the tube is contractible in the ambient space by a normal disk. These loops and the punctured sphere generate the surface fundamental group. The fold is an isomorphism on fundamental groups, so every resulting inclusion kills that group.

In the universal cover, lift the original immersed sphere with its basing. The two disks at each operation admit the very same lifted connecting tube: the path along the host arc and the path back on the sphere form the null loop just checked. The lifted annulus and the two old disks differ by the boundary of the normal disk bundle over the lifted arc. It follows that the new lifted fundamental class equals the old lifted sphere class. This also applies when two changed spheres use different paths near a common sheet, since the argument for each sphere compares chains in the ambient cover, without requiring disjoint comparison chains.

A map of a closed oriented surface to a simply connected complex is determined up to based homotopy by its fundamental class in second homology. Indeed, collapse the one-skeleton after a based null-homotopy on it and use the degree-two Hurewicz isomorphism. Projecting back from the universal cover gives (7).

Finally the ordinary self-intersection of the resulting class vanishes. The two summands in (7) are supported in disjoint interiors and have opposite self-intersections, since reflection reverses ambient orientation. An oriented two-plane bundle on a closed oriented surface is classified by its Euler number. For the normal bundle that number is this self-intersection, proving triviality. \(\square\)

The construction has used no Whitney move in dimension four. Removing pairs of intersections here costs genus. Keeping the map on fundamental groups trivial is what makes that cost permissible.

\section*{6.\enspace The chain transfer across the collapsed surfaces}\label{I-the-chain-transfer-across-the-collapsed-surfaces}

Write \(C\) for \(D\) minus the interiors of the tubular neighborhoods of the \(\Sigma_l\). It is connected by general position. Each boundary component is \(\Sigma_l\times S^1\), with free integral homology. Its separate collapse gives \(Z\). As in Section 3, this model is homotopy equivalent to

\[
T=D\cup\bigcup_l\mathrm{cone}(\Sigma_l). \tag{8}
\]

All maps \(D\to T\) are understood to be the canonical inclusions in the respective models. Replacing the inclusions of the surfaces by the attaching maps (7) in the mapping cones does not change the homotopy type relative to \(D\). This follows by inserting their homotopies on collars. Every surface has trivial image on fundamental groups, so \(\pi_1T=\pi\).

Here is an explicit cellular comparison which avoids a divisibility assumption on a homotopy obstruction. Choose a CW model \(D'\) for \(D\) in which the two copies of \(A\) map cellularly and a common retraction to \(A\) restricts to the identity on both. For instance attach a separate mapping cylinder of each \(i_\pm\) to \(D\) along its target. Identify the two basepoint intervals to one, or use reduced based mapping cylinders. The maps \(ri_\pm\simeq 1_A\) extend \(r\) along them. Cellular approximation relative to the copies of \(A\) gives the retraction. The based cylinders preserve the previous choices of lifts.

Use a CW structure on each \(\Sigma_l\) with one vertex and one face. After the replacements its attaching map into \(D'\) is constant on its one-skeleton, and on the two-cell it is the pinched pair of the two attaching maps \(\alpha_l\) into the copies of \(A\). Use based pinches of degree \(+1\) to each sphere. In particular with the based lifts, the boundary of the coned two-cell in the mapping cone consists of

\[
(i_+)_{\#}\partial e_l+(i_-)_{\#}\partial e_l ,        \tag{9}
\]

where \(e_l\) is the corresponding three-cell of \(Y\). There is no term involving the coned surface edges. Indeed their coefficients are the ordinary cellular boundary coefficients of the surface two-cell, all zero, since the coefficient system on the surface is constant. Formula (9) is an identity of cellular chains over \(\mathbb{Z}\pi\). The two terms use the same basing because the connecting arcs used to define (7) project to a retraced path.

Map the resulting cone model to \(Y\) by the retraction \(D'\to A\), and on each coned surface by the cone of its degree-two map to the attaching sphere followed by the characteristic map of \(e_l\). The degree-two map is the degree-one \(\delta_l\) followed by the pinch and fold of the two spheres. This defines a continuous map \(v:T\to Y\) on this model, inducing the identity on \(\pi\). Its cellular projection of the distinguished coned face has coefficient two on \(e_l\) and zero on the other three-cells. To work with based cones one may collapse the chosen basepoint radii in both source and target; they are trees. Alternatively use unreduced cones, preserving the radii, and take cellular approximation relative to \(D'\). The relative degree gives the same coefficient since \(A\) has dimension two.

Define a chain map from \(Y\) into this model by the sum of the two inclusions on \(A\) and by sending each \(e_l\) to its distinguished coned face. Equation (9) proves the chain identity. The composite with \(v\) is twice the identity. Passing through the homotopy equivalences gives a map \(Z\to Y\) and a chain transfer of multiplier two, over the integral group ring. Equivalences and based homotopies here lift to the pulled-back covers.

Now use Lemmas 2 and 3, composing the transfer from \(Y\) with a chain homotopy inverse of the collapse \(Z_c\to Z\) and then with the weighted lift of Lemma 2 through degree three. The source of this chain map has dimension three, so the truncation is sufficient. Projection multiplies by \(2\cdot6=12\) up to chain homotopy. The geometric map from the closed four-manifold is onto on fundamental groups. If there are no three-cells, one may instead fold the double of the thickening directly. Explicitly, if the two composites are \(6\,1+dH+Hd\)
and \(2\,1+dK+Kd\), the composite in the target has homotopy
\(6K+v_* H s\) to \(12\,1\), where \(s\) is the transfer of
multiplier two and the coned models are identified up to chain
homotopy. No division is used. This proves the four-manifold assertion.

\section*{7.\enspace Context and scope}\label{I-foundations-scope-and-priority}

Coning peripheral tori to realize arbitrary presentations occurs in \href{https://arxiv.org/pdf/1008.1311\#page=10}{Aitchison, Theorems 3 and 5}. \href{https://arxiv.org/pdf/1104.4814\#page=1}{Panov and Petrunin, Theorem 1.4 and Corollary 1.5} realize arbitrary finitely presented groups by three-dimensional quotients with local groups of order a power of two, including a quotient by an involution. Transfer from an involution quotient after inverting two already gives related statements about group homology in degrees up to two. The handlebody argument in Section 3 retains the specific homotopy type at the coned stage, including the two-cells in excess of a group presentation needed to describe its fundamental group.

The steps using handles, tubing, bordism, cap products and negative curvature are established techniques. The proposed new assertion is the simultaneous integral transfer (1) for the actual target, in particular the four-dimensional construction using (4) and (7). No integral half of an equivariant intersection form was assumed. Such a shortcut would be especially problematic in view of \href{https://arxiv.org/abs/2611.37485}{Nicholson and Teichner, Theorem A}. The proof does not give a four-dimensional manifold homotopy retract for arbitrary three-complexes. Nor does the transfer identify division-ring Betti numbers or homology along residual chains in the source.

For comparison, \href{https://arxiv.org/pdf/1610.03937\#page=1}{Liu and Sun,
Theorem 1.1} give virtual degree-one domination for closed oriented
three-manifold targets. Here the target can be a finite complex.
\href{https://arxiv.org/pdf/2607.24462\#page=3}{Grant, Jung and Schutte,
Theorems 1.1 and 1.2} study the realization of twisted classes with
a specified integral local system. Our question asks for one integral
chain homotopy before varying the coefficients. We do not claim that
either multiplier is best among all geometric constructions.

\section*{Verification and provenance}
\begingroup\small
The accompanying \texttt{Weights.lean} checks the nine weights and divisibility of the sum by six under cubic cancellation. \texttt{Lift.lean} verifies the cone chain identity from filling data and the multiplier calculation with homotopy terms in a single degree. The script \texttt{verify.py} checks a finite list of weight systems and a two-term integral complex. The program does not construct the manifolds, the fillings or the equivariant attaching maps.

This article revises part of an \href{https://github.com/jiaruiz077-cloud/F06-math-/blob/ac753362ee1eec3bae316aa7ad30d31433d0776c/35-36-Homological-Transfer-and-Domination-with-Local-Coefficients.pdf}{earlier public preprint}. Generative AI contributed substantially to the mathematical arguments and writing. OpenAI Codex assisted with literature comparisons, revision, Lean proofs and finite checks. An earlier Gemini-assisted review informed the verification scope. The attached Lean proofs were written separately. No external peer review is claimed.\par\endgroup
\section*{Selected references}
\begingroup\small
I. R. Aitchison, \href{https://arxiv.org/abs/1008.1311}{All finitely presentable groups from link complements and Kleinian groups}.

M. Grant, M. Jung and B. Schutte, \href{https://arxiv.org/abs/2607.24462}{On realisability of twisted homology}.

Y. Liu and H. Sun, \href{https://arxiv.org/abs/1610.03937}{Virtual 1-domination of 3-manifolds}.

J. Nicholson and P. Teichner, \href{https://arxiv.org/abs/2611.37485}{Non-hyperbolic intersection forms on doubles of 2-complexes}.

D. Panov and A. Petrunin, \href{https://arxiv.org/abs/1104.4814}{Telescopic actions}.
\par\endgroup
\end{document}